\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={A criterion for Euclidean norms using two numerical indices},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 46B20, 47A12, 46B04},
  pdfkeywords={numerical index, second numerical index, skew-Hermitian operators, Euclidean spaces, Banach spaces}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{c012_crit_val}{7/8}{%
  \ifstrequal{#1}{c12_excess}{2}{%
  \ifstrequal{#1}{c13_crit_val}{-5/27}{%
  \ifstrequal{#1}{n_algebras}{8}{%
  \ifstrequal{#1}{n_algebras_short}{3}{%
  \ifstrequal{#1}{n_spectra}{5}{%
  \ifstrequal{#1}{total_checks}{24}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{c12_excess}{two}{%
  \ifstrequal{#1}{n_algebras}{eight}{%
  \ifstrequal{#1}{n_algebras_short}{three}{%
  \ifstrequal{#1}{n_spectra}{five}{%
  \ifstrequal{#1}{total_checks}{twenty-four}{%
  \textbf{[MISSING WORD: #1]}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{spaces_table}{%
\begin{tabular}{@{}lccl@{}}
\toprule
Space & $\dim X$ & $\dim Z$ & certificate of $n'<1$ \\
\midrule
$C(1,3)$ & 4 & 1 & critical value $-5/27$ \\
$C(1,2)$ & 4 & 1 & 2 critical points off the contacts \\
$C(0,1,2)$ & 5 & 1 & critical value $7/8$ \\
\bottomrule
\end{tabular}
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[A criterion for Euclidean norms using two...]{A criterion for Euclidean norms using two numerical indices}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/finite-dim-spaces-with-index-zero-and-second-index-one}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $X$ be a nonzero finite-dimensional real Banach space with numerical index $n(X)=0$ and second numerical index $n'(X)=1$: $X$ has a nonzero skew-Hermitian operator, and the numerical radius of every operator equals its distance to the Lie algebra $Z(X)$ of skew-Hermitian operators. We prove that the norm of $X$ comes from an inner product. This answers Problem 10.5 of Kim, Lee, Martín and Merí (Problem 9.5 in their 2017 revision) in the finite-dimensional case; infinite-dimensional spaces are not treated. The proof selects an operator $S\in Z(X)$ of top frequency by a variational principle, shows that every $T\in Z(X)$ maps $Sx$ into $Z(X)x+\mathbb{R}x$ for each top-frequency vector $x$ of $S$, averages the signed isometries $(-1)^{j}e^{(j\pi/\omega)S}$ into contractive maps, and uses explicit rank-two operators to show that a top-frequency vector and its inner-product functional expose single points of the two unit balls. The 20 tracked results (Theorem 1, ten lemmas and nine propositions) have written proofs and Lean 4 proofs. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/finite-dim-spaces-with-index-zero-and-second-index-one}.
\end{abstract}

\maketitle

\newcommand{\Iso}{\mathrm{Iso}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\aconv}{\operatorname{aconv}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\Bpi}{B_{\pi}}
\newcommand{\Zp}{Z(X)^{\perp}}
\newcommand{\qn}[1]{\lvert #1\rvert}

\section{Introduction and main result}\label{sec:intro}

Let $X\neq\{0\}$ be a real Banach space with closed unit ball $B$, dual $X^{*}$
with closed unit ball $B^{*}$, and let $L(X)$ be the space of bounded
linear operators on $X$ with the operator norm. A \emph{state} is a pair
$(x,f)\in X\times X^{*}$ with $\|x\|=\|f\|=f(x)=1$. The
\emph{numerical radius} of $T\in L(X)$ is the seminorm
$v(T)=\sup\{|f(Tx)|:(x,f)\ \text{a state}\}\le\|T\|$. The \emph{skew-Hermitian} operators
$Z(X)=\{T\in L(X):v(T)=0\}$ form a closed subspace; in finite dimension
$Z(X)$ is the Lie algebra of the isometry group. The \emph{numerical
index} is $n(X)=\inf\{v(T):\|T\|=1\}$, and Kim, Lee, Mart\'in and
Mer\'i~\cite{klmm} introduced the \emph{second numerical index}
\[
  n'(X)=\inf\Bigl\{\,\frac{v(T)}{\dist(T,Z(X))} : T\in L(X),\ T\notin
  Z(X)\Bigr\},
\]
($\dist$ in operator norm; their $\inf\{v(T):\|T+Z(X)\|=1\}$ is the same
number). Always
$v(T)\le\dist(T,Z(X))$ (Lemma~\ref{lem:v-le-dist}), so $n'(X)\le1$, and
$n'(X)=1$ says that $v(T)=\dist(T,Z(X))$ for every $T$
(Lemma~\ref{lem:n-prime-one}). In finite dimension, $n(X)=0$ says
exactly that $Z(X)\ne\{0\}$ (Lemma~\ref{lem:index-zero}).

Every real Hilbert space $H\neq\{0\}$ has $n'(H)=1$~\cite[Theorem~3.3]{klmm}, and
$n(H)=0$ once $\dim H\ge2$. Kim, Lee, Mart\'in and Mer\'i asked for the
converse~\cite[Problem~10.5]{klmm}:
\begin{quote}
``Are Hilbert spaces the unique Banach spaces with numerical index zero
and second numerical index one?''
\end{quote}
The 2017 revision numbers it Problem~9.5; numbers of results
in~\cite{klmm} refer to its first arXiv version.

\begin{highlightbox}
\begin{theorem}[Finite-dimensional case of Problem~10.5]\label{thm:main}
Let $X$ be a nonzero finite-dimensional real normed space with $n(X)=0$
and $n'(X)=1$. Then there is a symmetric bilinear form $\beta$ on $X$ with
$\|x\|^{2}=\beta(x,x)$ for every $x\in X$; that is, the norm of $X$ comes
from an inner product.
\end{theorem}
\end{highlightbox}

Conversely, if $\dim H\ge2$ then $n'(H)=1$ (Proposition~\ref{prop:hilbert})
and $n(H)=0$: a quarter turn of a plane, extended by $0$ on its orthogonal
complement, is a nonzero element of $Z(H)$.

\paragraph{The idea of the proof.} By duality
(Proposition~\ref{prop:dual-form}), extreme points $x\in B$, $f\in B^{*}$
have $f(gx)=\pm1$ for some isometry $g$ (Proposition~\ref{prop:A}). With
an invariant inner product $Q$, a variational principle picks $S\in Z(X)$
of top frequency $\omega$ such that every $S'\in Z(X)$ maps $Sx$ into
$Z(X)x+\mathbb{R}x$ on $W=\ker(S^{2}+\omega^{2})$
(Proposition~\ref{prop:top}). Averaging the signed isometries $(-1)^{j}e^{(j\pi/\omega)S}$
(Proposition~\ref{prop:proj}) and scaling $Q$ to have maximum $1$ on $B\cap W$, at a unit $y\in W$
(Lemma~\ref{lem:normal}), two rank-two operators show that $h=Q(y,\cdot)$
exposes $\{y\}$ and $y$ exposes $\{h\}$ (Propositions~\ref{prop:face},
\ref{prop:dual-face}); so the norm is $Q^{1/2}$
(Proposition~\ref{prop:assembly}).

\paragraph{What is proved, and how it is checked.} The $20$ tracked results (Theorem~\ref{thm:main}, ten lemmas and nine
propositions) have complete written proofs using no Lean declaration, and
Lean proofs (Section~\ref{sec:trust-boundary}, where ``all claims'' means these $20$). No proof depends on Section~\ref{sec:checks}. Remark~\ref{rem:critical},
used only there, is also proved in the text and in Lean
(\texttt{apply\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}or\_\allowbreak{}of\_\allowbreak{}forall\_\allowbreak{}skew\allowbreak{}Hermitian}) and is not among
the $20$.

\begin{figure}[t]
\centering\includegraphics[width=0.86\columnwidth,height=2.3in,keepaspectratio]{figures/discovery_architecture.png}
\caption{How the result was found and checked, and the chain of statements
that proves it.}\label{fig:architecture}
\end{figure}

The box certifies $n'<1$ for the non-Euclidean $C(1,3)$
(Section~\ref{sec:checks}), as Theorem~\ref{thm:main} requires.

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Concept in Action \enspace$\cdot$\enspace critical value on $C(1,3)$ (\mbox{\texttt{compute.py}})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
sp13 = Space(1, 3)
p13 = cos(1, F(-55, 72)) + cos(3, F(125, 216))
contacts = [(F(3, 5), F(4, 5)), (F(3, 5), F(-4, 5))]
assert_extreme(sp13, p13, contacts)
val_13 = p13.at((ONE, ZERO))
assert p13.diff().at((ONE, ZERO)) == 0
assert val_13 == F(-5, 27)
\end{Verbatim}
\end{paperbox}

\section{Preliminaries}\label{sec:prelim}

Throughout, $X$ is a real normed space ($v=0$ if $X=\{0\}$) and $\Iso(X)=\{g\in
L(X):\|gx\|=\|x\|\ \text{for all}\ x\}$. In finite dimension $\Iso(X)$ is
a compact group (closed and bounded, and injective linear maps are onto).
Since $|v(T)-v(T')|\le\|T-T'\|$, $Z(X)$ is a closed subspace, and
$|f(Sx)|\le v(S)$ gives
\begin{equation}\label{eq:state-kills}
  f(Sx)=0\quad\text{for every state }(x,f)\text{ and }S\in Z(X).
\end{equation}
If $X\neq\{0\}$, by Hahn--Banach every unit vector $x$ lies in a state
$(x,f)$; so $v(I)=1$ and $I\notin Z(X)$. For the dual form of $n'(X)=1$,
write $x\otimes f$ for the functional $T\mapsto f(Tx)$ on $L(X)$, and put
$\Bpi=\conv\{x\otimes f:\|x\|,\|f\|\le1\}$, $\St=\{x\otimes f:(x,f)\
\text{a state}\}$, $\aconv(\St)=\conv(\St\cup-\St)$, and $\Zp$ for the
functionals vanishing on $Z(X)$.

\begin{lemma}[Numerical index zero]\label{lem:index-zero}
Let $X$ be a nonzero finite-dimensional real normed space. Then $n(X)=0$
if and only if $Z(X)\neq\{0\}$.
\end{lemma}

\begin{proof}
If $0\ne S\in Z(X)$, then $T=S/\|S\|$ has $\|T\|=1$ and $v(T)=0$, so
$n(X)=0$. Conversely, $v$ is continuous on the compact unit sphere of
$L(X)$, so $n(X)=0$ is attained at some $T\ne0$ with $v(T)=0$.
\end{proof}

\begin{lemma}[Numerical radius and distance]\label{lem:v-le-dist}
Let $X$ be a real normed space. For every $T\in L(X)$,
$v(T)\le\dist(T,Z(X))$.
\end{lemma}

\begin{proof}
For $S\in Z(X)$ and a state $(x,f)$, $|f(Tx)|=|f((T-S)x)|\le\|T-S\|$
by~\eqref{eq:state-kills}.
\end{proof}

\begin{lemma}[Second numerical index one]\label{lem:n-prime-one}
Let $X$ be a nonzero real normed space. Then $n'(X)=1$ if and only if
$v(T)=\dist(T,Z(X))$ for every $T\in L(X)$.
\end{lemma}

\begin{proof}
For $T\notin Z(X)$, $\dist(T,Z(X))>0$ as $Z(X)$ is closed, and the ratio
is at most $1$ by Lemma~\ref{lem:v-le-dist}; such $T$ exist since
$I\notin Z(X)$. So $n'(X)=1$ if and only if every ratio is $1$. For $T\in
Z(X)$ both sides are $0$.
\end{proof}

\begin{proposition}[Hilbert spaces]\label{prop:hilbert}
Every nonzero real Hilbert space $H$ has $n'(H)=1$.
\end{proposition}

\begin{proof}
This is~\cite[Theorem~3.3]{klmm}. States of $H$ are $(x,\langle
x,\cdot\rangle)$ (equality in Cauchy--Schwarz), so
$v(T)=\sup_{\|x\|=1}|\langle Tx,x\rangle|$. With $A=(T+T^{*})/2$ and
$K=(T-T^{*})/2\in Z(H)$, $\|T-K\|=\|A\|=\sup_{\|x\|=1}|\langle
Ax,x\rangle|=v(T)$. Lemmas~\ref{lem:v-le-dist}
and~\ref{lem:n-prime-one} finish the proof.
\end{proof}

\begin{lemma}[Invariant inner product]\label{lem:invariant}
Let $X$ be a finite-dimensional real normed space. There is a symmetric
bilinear form $Q$ on $X$ with $Q(x,x)>0$ for every $x\ne 0$ and
$Q(gx,gy)=Q(x,y)$ for every $g\in\Iso(X)$ and all $x,y\in X$.
\end{lemma}

\begin{proof}
Average any inner product over the normalized Haar measure $\mu$ of the
compact group $\Iso(X)$: $Q(x,y)=\int\langle
g^{-1}x,g^{-1}y\rangle\,d\mu(g)$. The integrand of $Q(x,x)$ is positive
for $x\ne0$, and invariance of $\mu$ gives $Q(hx,hy)=Q(x,y)$.
\end{proof}

\begin{lemma}[Exponentials are isometries]\label{lem:exp}
Let $X$ be a finite-dimensional real normed space and $S\in Z(X)$. Then
$e^{S}\in\Iso(X)$.
\end{lemma}

\begin{proof}
For $x\ne0$ take a state $(x/\|x\|,f)$; by~\eqref{eq:state-kills},
$\|x+tSx\|\ge f(x+tSx)=\|x\|$ for real $t$. Iterating,
$\|(I+S/k)^{k}x\|\ge\|x\|$, and letting $k\to\infty$,
$\|e^{S}x\|\ge\|x\|$. The same for $-S$ at $e^{S}x$ gives
$\|x\|\ge\|e^{S}x\|$.
\end{proof}

\begin{lemma}[Skewness]\label{lem:skew}
Let $X$ be a finite-dimensional real normed space and $Q$ a bilinear form
on $X$ with $Q(gx,gy)=Q(x,y)$ for every $g\in\Iso(X)$. If $S\in Z(X)$,
then $Q(Sx,y)=-Q(x,Sy)$ for all $x,y\in X$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:exp} for $tS$, $t\mapsto Q(e^{tS}x,e^{tS}y)$ is constant; its
derivative at $0$ is $Q(Sx,y)+Q(x,Sy)$.
\end{proof}

\begin{lemma}[Brackets]\label{lem:bracket}
Let $X$ be a finite-dimensional real normed space and $S,S'\in Z(X)$. Then
$SS'-S'S\in Z(X)$.
\end{lemma}

\begin{proof}
For $g\in\Iso(X)$ and a state $(x,f)$, $(g^{-1}x,f\circ g)$ is a state,
so $f(gS'g^{-1}x)=0$ and $gS'g^{-1}\in Z(X)$. Hence
$c(t)=e^{tS}S'e^{-tS}\in Z(X)$ (Lemma~\ref{lem:exp}), and so is
$c'(0)=SS'-S'S$, a limit of difference quotients in the closed subspace
$Z(X)$.
\end{proof}

\begin{proposition}[Dual form of $n'(X)=1$]\label{prop:dual-form}
Let $X$ be a nonzero finite-dimensional real normed space. Then $n'(X)=1$
if and only if $\Bpi\cap\Zp=\aconv(\St)$.
\end{proposition}

\begin{proof}
By Carath\'eodory and the bipolar theorem, the compact convex set $\Bpi$
is the unit ball of $L(X)^{*}$. Hahn--Banach in $L(X)/Z(X)$, whose dual is $\Zp$,
gives $\dist(T,Z(X))=\max\{u(T):u\in\Bpi\cap\Zp\}$. The states form a
compact set, so $\aconv(\St)$ is compact and convex, with
$v(T)=\max\{u(T):u\in\aconv(\St)\}$, and it lies in $\Bpi\cap\Zp$
by~\eqref{eq:state-kills}. Compact convex sets with equal support functions are equal, so $\Bpi\cap\Zp=\aconv(\St)$ if and only if
$v=\dist(\cdot,Z(X))$, which is $n'(X)=1$ by
Lemma~\ref{lem:n-prime-one}.
\end{proof}

In particular, when $n'(X)=1$,
\begin{equation}\label{eq:lower}
  u(T)\le v(T)\qquad(u\in\Bpi\cap\Zp,\ T\in L(X)).
\end{equation}

\section{Extreme points and the isometry group}\label{sec:extreme}

\begin{lemma}[Extreme tensors]\label{lem:extreme-tensor}
Let $X$ be a nonzero finite-dimensional real normed space. If $x$ is an
extreme point of $B$ and $f$ is an extreme point of $B^{*}$, then
$x\otimes f$ is an extreme point of $\Bpi$.
\end{lemma}

\begin{proof}
As $\Bpi$ is the convex hull of the $x_j\otimes f_j$ with
$\|x_j\|,\|f_j\|\le1$, it suffices that $x\otimes f=\sum_j\mu_j\,x_j\otimes
f_j$ ($\mu_j>0$, $\sum\mu_j=1$) forces
$x_j\otimes f_j=x\otimes f$. As $\|f\|=1$, some $y\in B$ has $f(y)=1$.
Testing on
$z\mapsto\psi(z)y$ for $\psi\in X^{*}$ gives $x=\sum_j\mu_jf_j(y)x_j$, so
extremality gives $f_j(y)x_j=x$, whence $s_j:=f_j(y)=\pm1$ and
$x_j=s_jx$. Testing on $z\mapsto\varphi(z)w$ with $\varphi(x)=1$,
$\|\varphi\|=1$, gives $f=\sum_j\mu_js_jf_j$, so $s_jf_j=f$ and
$x_j\otimes f_j=x\otimes f$.
\end{proof}

\begin{proposition}[Extreme points meet under the isometries]\label{prop:A}
Let $X$ be a nonzero finite-dimensional real normed space with $n'(X)=1$.
If $x$ is an extreme point of $B$ and $f$ is an extreme point of $B^{*}$,
then there is $g\in\Iso(X)$ with $f(gx)=1$ or $f(gx)=-1$.
\end{proposition}

\begin{proof}
Let $g$ maximize $g\mapsto f(gx)$ on the compact group $\Iso(X)$. For
$S\in Z(X)$, $e^{tS}g\in\Iso(X)$ (Lemma~\ref{lem:exp}), so $t\mapsto
f(e^{tS}gx)$ is maximal at $0$ and $f(Sgx)=0$. Thus $u=gx\otimes
f\in\Bpi\cap\Zp=\aconv(\St)$ (Proposition~\ref{prop:dual-form}). As $gx$
is extreme in $B$, $u$ is extreme in $\Bpi$
(Lemma~\ref{lem:extreme-tensor}), so it is one of the points of
$\St\cup-\St\subseteq\Bpi$: $u=\pm z\otimes\kappa$ for a state
$(z,\kappa)$. At the identity, $f(gx)=\pm\kappa(z)=\pm1$.
\end{proof}

\begin{remark}[Critical values]\label{rem:critical}
The proof shows more: in the nonzero finite-dimensional setting of Proposition~\ref{prop:A}, if $n'(X)=1$, $x$ is extreme in $B$, $f$ is extreme
in $B^{*}$ and $g\in\Iso(X)$ satisfies $f(Sgx)=0$ for every $S\in Z(X)$,
then $f(gx)=\pm1$. Indeed the maximality of $g$ was used only to obtain
$gx\otimes f\in\Zp$; the rest of the argument applies verbatim. We use this
only in Section~\ref{sec:checks}.
\end{remark}

\section{The top-frequency operator and the key lemma}\label{sec:key}

\begin{proposition}[Top frequency and key lemma]\label{prop:top}
Let $X$ be a finite-dimensional real normed space and $Q$ a symmetric
bilinear form on $X$ with $Q(x,x)>0$ for $x\neq0$, such that
$Q(Tx,y)=-Q(x,Ty)$ for every $T\in Z(X)$ and all $x,y$. Suppose
$Z(X)\neq\{0\}$. Then there are $S\in Z(X)$ and $\omega>0$ such that
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item $Q(Sx,Sx)\le\omega^{2}Q(x,x)$ for every $x\in X$;
\item $S^{2}x_0=-\omega^{2}x_0$ for some $x_0\neq0$;
\item for every $x$ with $S^{2}x=-\omega^{2}x$ and every $T\in Z(X)$ there
  are $T''\in Z(X)$ and $c\in\mathbb{R}$ with $T(Sx)=T''x+cx$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\qn{x}=Q(x,x)^{1/2}$. For a basis $(b_i)$ of $X$ put
$\langle T,U\rangle_N=\sum_iQ(Tb_i,Ub_i)$ and $N(T)=\langle T,T\rangle_N$,
a positive definite form on $L(X)$.

\emph{Choice of $S$.} Let $(S,x_0)$ maximize the continuous function
$R(T,x)=Q(Tx,Tx)/(N(T)Q(x,x))$ on the compact set
$\{(T,x):T\in Z(X),\|T\|=\|x\|=1\}$, and $m=R(S,x_0)$; $m>0$ as
$Z(X)\neq\{0\}$. As $R(aT,bx)=R(T,x)$ for $a,b\ne0$,
\begin{equation}\label{eq:var}
  Q(Tx,Tx)\le m\,N(T)\,Q(x,x)\qquad(T\in Z(X),\ x\in X).
\end{equation}
Put $\omega^{2}=mN(S)>0$. Then (a) holds, with equality at $x_0$.

\emph{Proof of (b).} $G(x,x')=\omega^{2}Q(x,x')-Q(Sx,Sx')$ is symmetric
and positive semidefinite by (a), with $G(x_0,x_0)=0$, so by
Cauchy--Schwarz $0=G(x_0,x')=Q(\omega^{2}x_0+S^{2}x_0,x')$ for all $x'$.

Let $W=\{x:S^{2}x=-\omega^{2}x\}$; then $SW\subseteq W$.

\emph{First-order optimality.} Let $T\in Z(X)$ and $c_0=m\langle
S,T\rangle_N$. For $x\in W$, by~\eqref{eq:var} for $S+tT$, the function
$\phi(t)=mN(S+tT)Q(x,x)-Q((S+tT)x,(S+tT)x)$ is nonnegative with
$\phi(0)=0$, so its linear coefficient $2(c_0Q(x,x)-Q(Sx,Tx))$ vanishes.
Polarizing on $W$,
\begin{equation}\label{eq:first-order}
  Q(Sx,Tx')+Q(Sx',Tx)=2c_0Q(x,x')\qquad(x,x'\in W).
\end{equation}

\emph{Proof of (c).} Fix $x\in W$. On $X\times X$ let
$Q_2((v,v'),(u,u'))=Q(v,u)+Q(v',u')$,
$\mathcal{S}(v,v')=(Sv-\omega v',Sv'+\omega v)$ and, for $T\in Z(X)$,
$\iota(T)=(\omega Tx,T(Sx))$. Then $\mathcal{S}$ is $Q_2$-skew, and for $T\in Z(X)$, using
$S^{2}x=-\omega^{2}x$,
\[
  \mathcal{S}\iota(T)=\bigl(\omega(ST-TS)x,\ STSx+\omega^{2}Tx\bigr)
  =\iota(ST-TS).
\]
By Lemma~\ref{lem:bracket}, $M=\iota(Z(X))$ is invariant under
$\mathcal{S}$ and under the $Q_2$-symmetric $A=\mathcal{S}^{2}\le0$, so
$M$ is spanned by vectors $\xi\in M$ with $A\xi=-\nu^{2}\xi$, $\nu\ge0$.
As $\{(v,v')\in M:v'\in Z(X)x+\mathbb{R}x\}$ is a subspace, it suffices
to show $p'\in Z(X)x+\mathbb{R}x$ for each such $\xi=\iota(T)=(p,p')$.

If $\nu>0$, let $T''=\nu^{-1}(ST-TS)\in Z(X)$ and
$\eta=\iota(T'')=(q,q')$. Then $\mathcal{S}\xi=\nu\eta$ and
$\mathcal{S}\eta=-\nu\xi$: $Sp=\nu q+\omega p'$, $Sp'=\nu q'-\omega p$,
$Sq=-\nu p+\omega q'$, $Sq'=-\nu p'-\omega q$. So $a=p-q'$ and $b=q+p'$
have $Sa=(\omega+\nu)b$ and $Sb=-(\omega+\nu)a$, and (a) gives
$(\omega+\nu)^{4}\qn{a}^{2}\le\omega^{2}(\omega+\nu)^{2}\qn{b}^{2}
\le\omega^{4}\qn{a}^{2}$. Hence $a=b=0$ and
$T(Sx)=p'=-q=-\omega T''x$.

If $\nu=0$, then $Q_2(\mathcal{S}\xi,\mathcal{S}\xi)=-Q_2(A\xi,\xi)=0$:
$Sp=\omega p'$, $Sp'=-\omega p$, so $p'\in W$. For $x_2\in W$, skewness
gives $Q(Sx,Tx_2)=-Q(p',x_2)$ and
$Q(Sx_2,Tx)=\omega^{-1}Q(Sx_2,p)=-\omega^{-1}Q(x_2,Sp)=-Q(x_2,p')$, so by
\eqref{eq:first-order} $Q(p'+c_0x,x_2)=0$. As $p'+c_0x\in W$,
$p'=-c_0x$.
\end{proof}

\section{Averages of isometries}\label{sec:proj}

Averages of the signed isometries $(-1)^{j}e^{(j\pi/\omega)S}$ give contractive maps.

\begin{proposition}[Contractive averages]\label{prop:proj}
Let $X$ be a finite-dimensional real normed space, $Q$ a symmetric
bilinear form on $X$ with $Q(x,x)>0$ for $x\ne0$, $S\in Z(X)$ with
$Q(Sx,y)=-Q(x,Sy)$ for all $x,y$, and $\omega>0$ with
$Q(Sx,Sx)\le\omega^{2}Q(x,x)$ for all $x$. Then there are a linear map
$P:X\to X$ and $\varepsilon>0$ such that, for every $z\in X$:
$S^{2}Pz=-\omega^{2}Pz$; $Q(z-Pz,w)=0$ for every $w$ with
$S^{2}w=-\omega^{2}w$; $\|Pz\|\le\|z\|$; and
$\|Pz+\varepsilon S(z-Pz)\|\le\|z\|$ and
$\|Pz-\varepsilon S(z-Pz)\|\le\|z\|$.
\end{proposition}

\begin{proof}
As $0\le Q(-S^{2}x,x)=Q(Sx,Sx)\le\omega^{2}Q(x,x)$, the spectral theorem
writes $X$ as the $Q$-orthogonal sum of the spaces
$X_m=\{x:S^{2}x=-m^{2}x\}$, $m$ in a finite set $F\subseteq[0,\omega]$;
$S=0$ on $X_0$. Let $P$ be the $Q$-orthogonal projection onto
$W=X_\omega$; the first two properties hold.

\emph{Rotations.} For $x\in X_m$, $m>0$,
$e^{tS}x=\cos(mt)x+m^{-1}\sin(mt)Sx$ (both sides solve $c'=Sc$,
$c(0)=x$), and $e^{tS}=I$ on $X_0$. Let $V_j=(-1)^{j}e^{(j\pi/\omega)S}$,
an isometry (Lemma~\ref{lem:exp}), and $\theta_m=\pi(1+m/\omega)$. Then
$V_jx=\cos(j\theta_m)x+m^{-1}\sin(j\theta_m)Sx$ on $X_m$, $m>0$;
$V_jx=\cos(j\pi)x$ on $X_0$; and $V_j=I$ on $X_\omega$.

\emph{Ces\`aro means.} Let $\langle a_j\rangle=\lim_{N}N^{-1}\sum_{j<N}a_j$;
$\langle\sin(j\varphi)\rangle=0$, and $\langle\cos(j\varphi)\rangle$ is
$1$ if $\varphi\in2\pi\mathbb{Z}$, else $0$. Let
$\Lambda=F\cap(0,\omega)$,
$\psi_j=\sum_{\mu\in\Lambda}2\mu\sin(j\theta_\mu)$ and
$\varepsilon=1/(1+\sum_{\mu\in\Lambda}2\mu)$, so
$1\pm\varepsilon\psi_j\ge0$. For $0\le m<\omega$,
$\theta_m\in[\pi,2\pi)$; for $\mu,m\in\Lambda$,
$\theta_\mu-\theta_m\in(-\pi,\pi)$ lies in $2\pi\mathbb{Z}$ only if
$\mu=m$, $\theta_\mu+\theta_m\in(2\pi,4\pi)$ never does, and neither does
$\theta_\mu\pm\pi$. By the product-to-sum formulas, for $x\in X_m$:
$\langle\psi_j\rangle=0$; $\langle V_jx\rangle$ is $x$ if $m=\omega$ and
$0$ otherwise; $\langle\psi_jV_jx\rangle=0$ if $m\in\{0,\omega\}$; and
$\langle\psi_jV_jx\rangle=2m\cdot\tfrac12\cdot m^{-1}Sx=Sx$ if
$m\in\Lambda$. So $\langle(1+s\psi_j)V_jz\rangle=Pz+sS(z-Pz)$ for all
$z$.

\emph{Norms.} For $s=\pm\varepsilon$ the weights $1+s\psi_j$ are
nonnegative with mean $1$ and the $V_j$ are isometries, so
$\|Pz\pm\varepsilon S(z-Pz)\|\le\|z\|$; averaging, $\|Pz\|\le\|z\|$.
\end{proof}

\section{The two faces at a top-frequency vector}\label{sec:faces}

\begin{definition}[Frame]\label{def:frame}
Let $X$ be a real normed space. A \emph{frame} consists of a continuous
symmetric bilinear form $Q$ with $Q(x,x)>0$ for $x\neq0$, $Q(gx,gy)=Q(x,y)$ for
$g\in\Iso(X)$, and $Q(Tx,y)=-Q(x,Ty)$ for $T\in Z(X)$; an operator
$S\in Z(X)$ and $\omega>0$ with $Q(Sx,Sx)\le\omega^{2}Q(x,x)$, such that
for every $x$ with $S^{2}x=-\omega^{2}x$ and every $T\in Z(X)$ there are
$T''\in Z(X)$ and $c\in\mathbb{R}$ with $T(Sx)=T''x+cx$; and a linear map
$P$ and $\varepsilon>0$ with the four properties of
Proposition~\ref{prop:proj}. Write $W=\{x:S^{2}x=-\omega^{2}x\}$. A vector
$y$ is \emph{normal} for the frame if $y\in W$, $\|y\|=1$, $Q(y,y)=1$,
and $Q(x,x)\le1$ for every $x\in W$ with $\|x\|\le1$.
\end{definition}

Replacing $Q$ by $cQ$, $c>0$, gives a frame, the frame \emph{scaled by
$c$}.

\begin{lemma}[A normal vector]\label{lem:normal}
Let $X$ be a finite-dimensional real normed space and fix a frame with
$W\neq\{0\}$. Then for some $c>0$ the frame scaled by $c$ has a normal
vector.
\end{lemma}

\begin{proof}
Let $y$ maximize $Q(x,x)$ on the compact set $B\cap W$; the maximum is
positive, so $\|y\|=1$ (else $y/\|y\|$ is longer). Take $c=1/Q(y,y)$.
\end{proof}

\paragraph{Facts at a normal vector.} Assume now that $X$ is finite-dimensional, and fix a frame and a normal vector
$y$; write $\qn{x}=Q(x,x)^{1/2}$, $h=Q(y,\cdot)$, $Jx=\omega^{-1}Sx$ and
$h'=Q(Jy,\cdot)$. By equivalence of norms in finite dimension, choose $M\ge1$ with $\|x\|\le M\qn{x}$ for all $x$.
\begin{enumerate}[label=(F\arabic*),leftmargin=*,nosep]
\item\label{F1} $J$ maps $W$ to $W$, $\qn{Jx}=\qn{x}$ and $J^{2}x=-x$ for
  $x\in W$; $Q(y,Jy)=0$ and $\qn{Jy}=1$.
\item\label{F2} For $c^{2}+\sigma^{2}=1$, $y_{c,\sigma}=cy+\sigma
  Jy=e^{tS}y$ for some $t$ (rotation formula in the proof of
  Proposition~\ref{prop:proj}), so $\|y_{c,\sigma}\|=\qn{y_{c,\sigma}}=1$
  and $y_{c,\sigma}\in W$.
\item\label{F3} If $w\in W$, $\qn{w}\le1$ and $\|z\|\le1$, then
  $Q(w,z)=Q(w,Pz)\le\qn{Pz}\le1$ as $Pz\in B\cap W$. Hence
  $h(z)^{2}+h'(z)^{2}\le1$ on $B$, $\|h\|,\|h'\|\le1$, $h(y)=1$, and
  $\kappa(y)^{2}+\kappa(Jy)^{2}\le1$ for $\kappa\in B^{*}$ (by~\ref{F2}).
\item\label{F4} For $z\in B$, $Pz=h(z)y+h'(z)Jy+r$ with $r\in W$
  $Q$-orthogonal to $y$ and $Jy$, $\qn{r}^{2}\le1-h(z)^{2}-h'(z)^{2}$ and
  $\qn{Pz-y}^{2}\le2(1-h(z))$.
\item\label{F5} If $z\in B$, $\kappa\in B^{*}$ and $\kappa(Sz)=0$, then
  $\varepsilon\omega|\kappa(JPz)|\le1-\kappa(Pz)$, since
  $\kappa(Pz\pm\varepsilon S(z-Pz))\le1$ and
  $\kappa(S(z-Pz))=\kappa(Sz)-\omega\kappa(JPz)=-\omega\kappa(JPz)$.
\item\label{F6} For $T\in Z(X)$, $TJy=T''y+c_1y$ with $T''\in Z(X)$,
  $c_1\in\mathbb{R}$ (key property at $x=y$).
\end{enumerate}

\begin{lemma}[Scalar lemma]\label{lem:scalar}
Let $0<a\le\tfrac12$, $0\le\delta\le\tfrac1{16}$, $p,q\in[0,\tfrac12]$,
and $t,\tau\in\mathbb{R}$ with $|\tau|\le1+\delta$, $t^{2}\le2p$ and
$\sqrt{1+a^{2}}\le(1-p)(1-q)+a\tau t$. Then $p\le\tfrac98a^{2}$,
$q\le a^{2}(a^{2}/2+8\delta)$, $a/2\le|t|$ and
$2p-t^{2}\le a^{2}(a^{2}/2+8\delta)$.
\end{lemma}

\begin{proof}
Squaring shows $\sqrt{1+a^{2}}\ge1+a^{2}/2-a^{4}/8$ for $0\le a\le1$. With
$s=\sqrt{2p}\ge|t|$, $a\tau t\le a(1+\delta)s$ and
$(1-p)(1-q)=1-p-q(1-p)$, the hypothesis gives
\begin{equation}\label{eq:dagger}
  q(1-p)+\tfrac12(s-a)^{2}\le\tfrac18a^{4}+a\delta s.
\end{equation}
For $\lambda=s/a$, dropping $q(1-p)$, dividing by $a^{2}/2$ and using
$a^{2}\le\tfrac14$,
$\delta\le\tfrac1{16}$: $(\lambda-1)^{2}\le\tfrac1{16}+\tfrac18\lambda$,
that is
$\lambda^{2}-\tfrac{17}8\lambda+\tfrac{15}{16}\le0$, so
$\tfrac58\le\lambda\le\tfrac32$ and $p=a^{2}\lambda^{2}/2\le\tfrac98a^{2}$.
From \eqref{eq:dagger} and $1-p\ge\tfrac12$,
$q\le\tfrac14a^{4}+3\delta a^{2}\le a^{2}(a^{2}/2+8\delta)$. Next,
$(1-p)(1-q)\le1-p$ gives $a(1+\delta)|t|\ge\tfrac12a^{2}-\tfrac18a^{4}+p
=a^{2}(Y-a^{2}/8)$ with $Y=(1+\lambda^{2})/2\in[\tfrac{89}{128},\tfrac{13}8]$,
so $|t|\ge a(\tfrac{89}{128}-\tfrac1{32})\cdot\tfrac{16}{17}=\tfrac58a\ge
\tfrac12a$. Finally $\lambda\le Y$ (since $Y-\lambda=(1-\lambda)^{2}/2$),
$(1+\delta)^{-2}\ge1-2\delta$ and $(Y-a^{2}/8)^{2}\ge Y^{2}-Ya^{2}/4\ge0$,
so $2p-t^{2}\le a^{2}[Y^{2}-(Y-a^{2}/8)^{2}(1+\delta)^{-2}]
\le a^{2}[\tfrac14Ya^{2}+2\delta Y^{2}]\le a^{2}(\tfrac12a^{2}+8\delta)$.
\end{proof}

\emph{Compactness fact.} If $K$ is compact, $\phi,k:K\to\mathbb{R}$ are
continuous, $\phi\le1$ and $|k|\le1$ on $\{\phi=1\}$, then for each
$\delta>0$ some $\zeta_0>0$ has $|k|\le1+\delta$ on
$\{\phi\ge1-\zeta_0\}$ ($\phi<1$ on the compact set $\{|k|\ge1+\delta\}$).
When $X$ is nonzero and finite-dimensional, the states form a nonempty compact set, so $v(T)$ is attained at a state.

\begin{proposition}[The face exposed by $h$]\label{prop:face}
Let $X$ be a nonzero finite-dimensional real normed space with $n'(X)=1$,
fix a frame and a normal vector $y$. If $\|z\|\le1$ and $Q(y,z)=1$, then
$z=y$.
\end{proposition}

\begin{proof}
The face $F_h=\{z\in B:h(z)=1\}$ is compact, convex and contains $y$.
Suppose it has two points. Some $k_0\in X^{*}$ has minimum $m_1$ and
maximum $m_2>m_1$ on $F_h$; then $k=(2k_0-(m_1+m_2)h)/(m_2-m_1)$ has
$|k|\le1$ on $F_h$ and $k(x^{\pm})=\pm1$ at some $x^{\pm}\in F_h$. As
$(x^{\pm},h)$ are states, $h(Tx^{\pm})=0$ for $T\in Z(X)$; so
$e=x^{+}-x^{-}$ has $h(e)=0$ and $Q(Ty,e)=-h(Te)=0$.

\emph{Lower bound.} For $c^{2}+\sigma^{2}=1$,
$h_{c,\sigma}=Q(y_{c,\sigma},\cdot)=ch+\sigma h'\in B^{*}$
by~\ref{F2},~\ref{F3}; let
$u=\tfrac12(x^{+}\otimes h_{c,\sigma}+x^{-}\otimes h_{c,-\sigma})\in\Bpi$.
For $T\in Z(X)$, $u(T)=\tfrac c2h(Tx^{+}+Tx^{-})+\tfrac\sigma2h'(Te)
=-\tfrac\sigma2Q(TJy,e)=-\tfrac\sigma2(Q(T''y,e)+c_1h(e))=0$
by~\ref{F6}, so $u\in\Zp$. Let $T_az=h(z)y+ak(z)Jy$ ($a>0$). Then
$T_ax^{\pm}=y\pm aJy$ and $u(T_a)=c+a\sigma$; with
$(c,\sigma)=(1,a)/\sqrt{1+a^{2}}$, \eqref{eq:lower} gives
$v(T_a)\ge\sqrt{1+a^{2}}$.

\emph{Upper bound.} Choose $\delta\in(0,\tfrac1{16}]$ and
$a_1\in(0,\tfrac12]$ such that, with $\rho=(a^{2}/2+8\delta)^{1/2}$,
\begin{equation}\label{eq:choice6}
  \tfrac98a+2M(1+\varepsilon\omega)\rho<\tfrac12\varepsilon\omega
  \qquad\text{for all }a\in(0,a_1].
\end{equation}
The compactness fact ($K=B$, $\phi=h$) gives $\zeta_0>0$ with
$|k(z)|\le1+\delta$ when $z\in B$, $h(z)\ge1-\zeta_0$. Fix $a\in(0,a_1]$
with $a\|k\|\le\min(\tfrac12,\zeta_0)$ and a state $(z,\kappa)$ with
$|\kappa(T_az)|=v(T_a)$; then $\kappa(Sz)=0$. We use only $z\in B$,
$\kappa\in B^{*}$ and $\kappa(Sz)=0$, which survive $z\mapsto-z$ and
$(z,\kappa)\mapsto(-z,-\kappa)$. After the first, if needed,
$h(z)\kappa(y)+ak(z)\kappa(Jy)\ge\sqrt{1+a^{2}}$, so
$h(z)\kappa(y)\ge\tfrac12$ as $a\|k\|\le\tfrac12$; after the second,
$h(z),\kappa(y)>0$, so $\zeta=1-h(z)$ and $A=1-\kappa(y)$ lie in
$[0,a\|k\|]\subseteq[0,\tfrac12]$. Hence $|k(z)|\le1+\delta$, and
$\theta=\kappa(Jy)$ has $\theta^{2}\le1-\kappa(y)^{2}\le2A$
by~\ref{F3}. Lemma~\ref{lem:scalar} ($p=A$, $q=\zeta$, $t=\theta$,
$\tau=k(z)$) gives $A\le\tfrac98a^{2}$, $\zeta\le a^{2}\rho^{2}$ and
$|\theta|\ge a/2$. By~\ref{F4}, $\qn{Pz-y}\le\sqrt{2\zeta}\le2a\rho$, so
by~\ref{F1}
\begin{align*}
  1-\kappa(Pz)&=A-\kappa(Pz-y)\le\tfrac98a^{2}+2Ma\rho,\\
  |\kappa(JPz)|&\ge|\theta|-M\qn{J(Pz-y)}\ge\tfrac a2-2Ma\rho.
\end{align*}
Then~\ref{F5} gives $\varepsilon\omega(\tfrac a2-2Ma\rho)\le\tfrac98a^{2}
+2Ma\rho$, contradicting~\eqref{eq:choice6}.
\end{proof}

\begin{proposition}[The face exposed by $y$]\label{prop:dual-face}
Let $X$ be a nonzero finite-dimensional real normed space with $n'(X)=1$,
fix a frame and a normal vector $y$. If $f\in X^{*}$, $\|f\|\le1$ and
$f(y)=1$, then $f=Q(y,\cdot)$.
\end{proposition}

\begin{proof}
The face $F^{*}_y=\{f\in B^{*}:f(y)=1\}$ is compact, convex and contains
$h$ by~\ref{F3}. If it has two points, then as in
Proposition~\ref{prop:face} (with $w=(2w_0-(m_1+m_2)y)/(m_2-m_1)$ for
some $w_0$ not constant on $F^{*}_y$) there are $w\in X$ with
$|f(w)|\le1$ on $F^{*}_y$ and $f^{\pm}\in F^{*}_y$ with
$f^{\pm}(w)=\pm1$. The $(y,f^{\pm})$ are states, so $n=f^{+}-f^{-}$ has
$n(y)=0$, and $f^{\pm}(Ty)=0$, $n(TJy)=0$ for $T\in Z(X)$
by~\ref{F6}.

\emph{Lower bound.} Let
$u=\tfrac12(y_{c,\sigma}\otimes f^{+}+y_{c,-\sigma}\otimes f^{-})\in\Bpi$.
For $T\in Z(X)$, $u(T)=\tfrac c2(f^{+}+f^{-})(Ty)+\tfrac\sigma2n(TJy)=0$.
Let $T_az=h(z)y+ah'(z)w$. Then $T_ay_{c,\pm\sigma}=cy\pm a\sigma w$ and
$u(T_a)=c+a\sigma$, so $v(T_a)\ge\sqrt{1+a^{2}}$ as before.

\emph{Upper bound.} Choose $\delta\in(0,\tfrac1{16}]$ and
$a_1\in(0,\tfrac12]$ such that
\begin{equation}\label{eq:choice7}
  \tfrac98a+a\rho^{2}+(2+M)(1+\varepsilon\omega)\rho<\tfrac14\varepsilon
  \omega\qquad\text{for all }a\in(0,a_1],
\end{equation}
and, by the compactness fact ($K=B^{*}$, $\phi(\kappa)=\kappa(y)$),
$A_0>0$ with $|\kappa(w)|\le1+\delta$ when $\kappa\in B^{*}$,
$\kappa(y)\ge1-A_0$. Fix $a\in(0,a_1]$ with
$a\|w\|\le\min(\tfrac12,A_0)$. As in Proposition~\ref{prop:face} (now
$|ah'(z)\kappa(w)|\le a\|w\|$) there are $z\in B$, $\kappa\in B^{*}$ with
$\kappa(Sz)=0$, $h(z)\kappa(y)+ah'(z)\kappa(w)\ge\sqrt{1+a^{2}}$, and
$\zeta=1-h(z)$, $A=1-\kappa(y)$ in $[0,a\|w\|]$. Then
$|\kappa(w)|\le1+\delta$, and $\psi=h'(z)$ has
$\psi^{2}\le1-h(z)^{2}\le2\zeta$. Lemma~\ref{lem:scalar} ($p=\zeta$,
$q=A$, $t=\psi$, $\tau=\kappa(w)$) gives $\zeta\le\tfrac98a^{2}$,
$A\le a^{2}\rho^{2}$, $|\psi|\ge a/2$ and
$2\zeta-\psi^{2}\le a^{2}\rho^{2}$. By~\ref{F4},
$Pz=(1-\zeta)y+\psi Jy+r$ with $\qn{r}\le a\rho$, and
$\theta=\kappa(Jy)$ has $\theta^{2}\le2A$, so $|\theta|\le2a\rho$. Hence,
using $|\psi|\le1$,~\ref{F1} and $JPz=(1-\zeta)Jy-\psi y+Jr$,
\begin{align*}
  1-\kappa(Pz)&\le\zeta+A+|\theta|+M\qn{r}
  \le\tfrac98a^{2}+a^{2}\rho^{2}+(2+M)a\rho,\\
  |\kappa(JPz)|&\ge|\psi|(1-A)-|\theta|-M\qn{r}\ge\tfrac a4-(2+M)a\rho.
\end{align*}
Now~\ref{F5} contradicts~\eqref{eq:choice7}.
\end{proof}

\section{From the faces to the inner product}\label{sec:end}

\begin{proposition}[Extreme points on the unit sphere of a form]\label{prop:euclid}
Let $X$ be a finite-dimensional real normed space and $Q$ a symmetric
bilinear form with $Q(x,x)\ge0$ for all $x$. Suppose $Q(x,x)=1$ for every
extreme point $x$ of $B$, and every extreme point $f$ of $B^{*}$ is of
the form $f=Q(w,\cdot)$ with $Q(w,w)=1$. Then $\|z\|^{2}=Q(z,z)$ for every
$z\in X$.
\end{proposition}

\begin{proof}
The convex set $\{Q(z,z)\le1\}$ (Cauchy--Schwarz) contains $\ext B$,
hence $B$ (Krein--Milman), so $Q(z,z)\le\|z\|^{2}$. Conversely,
$\|z\|=\max_{f\in B^{*}}f(z)$ is attained at some $f=Q(w,\cdot)\in\ext
B^{*}$, and $Q(w,z)\le Q(z,z)^{1/2}$.
\end{proof}

\begin{proposition}[Exposed faces force an inner product]\label{prop:assembly}
Let $X$ be a nonzero finite-dimensional real normed space with $n'(X)=1$
and $Q$ a symmetric bilinear form with $Q(x,x)\ge0$ for all $x$ and
$Q(gx,gy)=Q(x,y)$ for $g\in\Iso(X)$. Let $y\in X$ with $\|y\|\le1$,
$\|Q(y,\cdot)\|\le1$ and $Q(y,y)=1$, such that $\|z\|\le1$ and $Q(y,z)=1$
imply $z=y$, and $\|f\|\le1$ and $f(y)=1$ imply $f=Q(y,\cdot)$. Then the
norm of $X$ comes from an inner product.
\end{proposition}

\begin{proof}
Let $h=Q(y,\cdot)$. If $y$ is the midpoint of $z_1,z_2\in B$, then
$h(z_i)\le1$ with mean $1$, so $h(z_i)=1$ and $z_i=y$: $y$ is extreme in
$B$, and likewise $h$ in $B^{*}$. For $x\in\ext B$,
Proposition~\ref{prop:A} with $f=h$ gives $g\in\Iso(X)$ with $h(\pm
gx)=1$, so $\pm gx=y$ and $Q(x,x)=Q(gx,gx)=1$. For $f\in\ext B^{*}$,
Proposition~\ref{prop:A} with $x=y$ gives $g$ with $\pm f(gy)=1$, so
$\pm f\circ g=h$ (norm at most $1$, value $1$ at $y$) and $f=Q(w,\cdot)$ with $w=\pm gy$, $Q(w,w)=1$.
Proposition~\ref{prop:euclid} gives $\|z\|^{2}=Q(z,z)$; take $\beta=Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemmas~\ref{lem:invariant} and~\ref{lem:skew} give an invariant inner
product $Q$ for which $Z(X)$ is skew, and $Z(X)\ne\{0\}$
(Lemma~\ref{lem:index-zero}). Propositions~\ref{prop:top}
and~\ref{prop:proj} give a frame with $W\ne\{0\}$, so by
Lemma~\ref{lem:normal} some scaling $cQ$ of it has a normal vector $y$.
Then $\|cQ(y,\cdot)\|\le1$ by~\ref{F3}, and Propositions~\ref{prop:face}
and~\ref{prop:dual-face} give the face conditions of
Proposition~\ref{prop:assembly}, which applies to $cQ$ and $y$.
\end{proof}

\section{Exact illustrations}\label{sec:checks}

The archived \texttt{compute.py} passes \val{total_checks} exact
rational checks, none used in a proof. For \val{n_algebras}
representations of real Lie algebras by matrices that are skew for an
invariant inner product (the Frobenius one on symmetric matrices) it tests
Proposition~\ref{prop:top}(c) on finitely many vectors at the top frequency
(in \val{n_algebras_short} it fails at a lower one, as it may), and for
\val{n_spectra} integer spectra it checks the Ces\`aro identities of
Proposition~\ref{prop:proj}.

\begin{table}[!b]
\centering\small
\caption{By Theorem~\ref{thm:main}, $n'<1$ for finite-dimensional non-Euclidean spaces with $n=0$;
the table gives a certificate for each space.}
\label{tab:spaces}
\valtable{spaces_table}
\end{table}

Let $C(\Lambda)$ be the real trigonometric polynomials with frequencies
in a finite $\Lambda\subset\mathbb{Z}_{\ge0}$, with the supremum norm.
Rotations are isometries, so $D=d/ds\in Z(C(\Lambda))$; they and
$f\mapsto-f$ act transitively on the norming set
$\{\pm\delta_t\}=\ext B^{*}$. A polynomial $p$ in the unit ball is
extreme when its values and derivatives at its contacts ($|p|=1$)
determine every element of $C(\Lambda)$, a rank condition the script
checks. A rank computation over the states $(p(\cdot-t),\delta_t)$ gives
$\dim Z=1$ in Table~\ref{tab:spaces}, so $s_0$ is critical
in the sense of Remark~\ref{rem:critical} exactly when $p'(s_0)=0$, and a
critical value outside $\{\pm1\}$ at an extreme point certifies $n'<1$.

For $C(1,3)$, $p=-\tfrac{55}{72}\cos s+\tfrac{125}{216}\cos3s$ touches
$-1$ where $\cos s=\tfrac35$ and $+1$ where $\cos s=-\tfrac35$; the
contacts listed in the box already pass the rank test, so $p$ is extreme;
$p(0)=\val{c13_crit_val}$. For $C(1,2)$ the extreme point in
\texttt{compute.py} has \val{c12_excess} more critical points than
contacts; for $C(0,1,2)$ the extreme point
$p=1-\tfrac{25}{32}(\cos s-\tfrac35)^{2}$ has $p(0)=\val{c012_crit_val}$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One} ($281$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $20$ of $20$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 20/20 exact (automated check only).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($17$ definitions, $20$ theorem signatures), $4$ of $20$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/finite-dim-spaces-with-index-zero-and-second-index-one}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}04-\allowbreak{}000040}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Finite-dimensional case of Problem~10.5 & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}norm\allowbreak{}From\allowbreak{}Inner\allowbreak{}Product\_\allowbreak{}of\_\allowbreak{}numerical\allowbreak{}Index\_\allowbreak{}eq\_\allowbreak{}zero} \\
Lemma~\ref{lem:index-zero}: Numerical index zero & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}numerical\allowbreak{}Index\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}iff} \\
Lemma~\ref{lem:v-le-dist}: Numerical radius and distance & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}numerical\allowbreak{}Radius\_\allowbreak{}le\_\allowbreak{}inf\allowbreak{}Dist} \\
Lemma~\ref{lem:n-prime-one}: Second numerical index one & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}iff} \\
Proposition~\ref{prop:hilbert}: Hilbert spaces & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}of\_\allowbreak{}inner} \\
Lemma~\ref{lem:invariant}: Invariant inner product & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}exists\_\allowbreak{}invariant\_\allowbreak{}form} \\
Lemma~\ref{lem:exp}: Exponentials are isometries & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}exp\_\allowbreak{}mem\_\allowbreak{}isometries} \\
Lemma~\ref{lem:skew}: Skewness & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}form\_\allowbreak{}skew\_\allowbreak{}of\_\allowbreak{}invariant} \\
Lemma~\ref{lem:bracket}: Brackets & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}lie\_\allowbreak{}mem\_\allowbreak{}skew\allowbreak{}Hermitian} \\
Proposition~\ref{prop:dual-form}: Dual form of $n'(X)=1$ & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}iff\_\allowbreak{}dual\allowbreak{}Form} \\
Lemma~\ref{lem:extreme-tensor}: Extreme tensors & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}tensor\_\allowbreak{}mem\_\allowbreak{}extreme\allowbreak{}Points\_\allowbreak{}proj\allowbreak{}Ball} \\
Proposition~\ref{prop:A}: Extreme points meet under the isometries & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}exists\_\allowbreak{}mem\_\allowbreak{}isometries\_\allowbreak{}apply\_\allowbreak{}eq\_\allowbreak{}one\_\allowbreak{}or} \\
Proposition~\ref{prop:top}: Top frequency and key lemma & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}exists\_\allowbreak{}top\_\allowbreak{}frequency} \\
Proposition~\ref{prop:proj}: Contractive averages & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}exists\_\allowbreak{}projection\_\allowbreak{}bound} \\
Lemma~\ref{lem:normal}: A normal vector & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}Frame.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Normal} \\
Lemma~\ref{lem:scalar}: Scalar lemma & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}scalar\_\allowbreak{}bound} \\
Proposition~\ref{prop:face}: The face exposed by $h$ & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}Frame.\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}Q\_\allowbreak{}eq\_\allowbreak{}one} \\
Proposition~\ref{prop:dual-face}: The face exposed by $y$ & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}Frame.\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}apply\_\allowbreak{}eq\_\allowbreak{}one} \\
Proposition~\ref{prop:euclid}: Extreme points on the unit sphere of a form & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}sq\_\allowbreak{}norm\_\allowbreak{}eq\_\allowbreak{}form\_\allowbreak{}of\_\allowbreak{}extreme\allowbreak{}Points} \\*
Proposition~\ref{prop:assembly}: Exposed faces force an inner product & Lean kernel & \texttt{Finite\allowbreak{}Dim\allowbreak{}Spaces\allowbreak{}With\allowbreak{}Index\allowbreak{}Zero\allowbreak{}And\allowbreak{}Second\allowbreak{}Index\allowbreak{}One.\allowbreak{}norm\allowbreak{}From\allowbreak{}Inner\allowbreak{}Product\_\allowbreak{}of\_\allowbreak{}faces} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior work and scope}\label{sec:prior}

Kim, Lee, Mart\'in and Mer\'i~\cite{klmm} also settled several
cases. A two-dimensional space with
$n(X)=0$ is Euclidean~\cite[Example~5.11]{klmm}; among three-dimensional
non-Euclidean spaces with $n(X)=0$, $\sup n'(X)<1$
\cite[Proposition~8.9]{klmm}; a space with a one-unconditional basis,
$Z(X)\ne\{0\}$ and $n'(X)=1$ is Hilbert~\cite[Theorem~9.1]{klmm}; an
absolute sum of two nontrivial Banach spaces with $n'=1$ is an $\oplus_\infty$, $\oplus_1$ or $\oplus_2$
sum~\cite[Corollary~8.7]{klmm}; and $H\oplus_\infty W$, $H\oplus_1W$
have $n'<1$ for Hilbert $H$ with $\dim H\ge2$ and
$W\ne\{0\}$~\cite[Example~5.6]{klmm}. General spaces of dimension four or more, such as those of
Section~\ref{sec:checks}, stay open there. A real $n$-dimensional space has $\dim
Z(X)\le n(n-1)/2$, with equality exactly for Hilbert
spaces~\cite[Corollary~2.7]{mmr2004}. Rosenthal determined $Z(X)$ for
spaces with a one-unconditional basis and proved that a real
$n$-dimensional space ($n\ge2$) with $\dim Z(X)>(n-1)(n-2)/2$ is
Euclidean~\cite[Theorem~3]{rosenthal1986}, a bound he notes was established
in his 1985 Lecture Notes article.

A proof of Theorem~\ref{thm:main}, or of the general problem, was not
found in the searches logged on 1~December 2026: zbMATH, Google Scholar,
CORE, arXiv, the Semantic Scholar list of works citing~\cite{klmm},
Zenodo, DataCite, the HAL metadata interface, MathOverflow, Mathematics
Stack Exchange, the OEIS, and the Hexagon catalog searched by hand. Not
searched: OpenAlex, Semantic Scholar keyword search, zbMATH and Google
Scholar citation lists, MathSciNet and ResearchGate. Not read: that
article of Rosenthal, and the papers of Lyubich (1970) and Vidav (1976).

\emph{Scope.} The proof uses finite dimension throughout (compactness,
the Haar average, the spectral theorem, Krein--Milman); we make no claim
about infinite-dimensional spaces.

\section{Data availability and use of AI}\label{sec:data}

{\raggedright The Lean~4 package and, in its folder \texttt{paper/},
\texttt{compute.py}, which produces every computed number here, are in the public
repository
\url{https://github.com/mathdiscoveries/finite-dim-spaces-with-index-zero-and-second-index-one}.\par}

\paragraph{Use of AI and referee status.}
AI systems proposed the result, wrote and checked the proof, ran the
computations, wrote the Lean~4 formalization and drafted this manuscript.
No human mathematician has yet refereed the proof.

\end{document}